\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[title]{appendix}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Riemann hypothesis for higher-rank zeta functions of curves of genus two},
  pdfauthor={Peter Graham},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\calR}{\mathcal R}
\newcommand{\calC}{\mathcal C}
\title{Riemann hypothesis for higher-rank zeta functions of curves of genus two}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 2, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24781020}\\
\small \href{https://github.com/6/clank-lab/tree/weng-genus-two-v1/results/weng-genus-two/checks}{Computer checks}\\
\small \href{https://github.com/6/clank-lab/tree/weng-genus-two-v1/results/weng-genus-two/lean}{Lean development}}

\begin{document}
\maketitle
\begin{abstract}
For a curve \(X\) over a finite field \(\F_q\), Lin Weng's rank-\(n\) zeta
function is a power series in \(T=q^{-ns}\). For \(\ell\ge0\), its
coefficient of \(T^\ell\) sums \((q^{h^0(X,E)}-1)/|\Aut(E)|\) over the
semistable vector bundles \(E\) on \(X\) of rank \(n\) and degree \(n\ell\)
defined over \(\F_q\). For \(n=1\) it is the usual zeta function of \(X\).
When \(X\) has genus two it is a rational function of \(T\) whose numerator
has degree four. We prove Weng's Riemann
hypothesis for every smooth projective geometrically connected curve of
genus two over every finite field and every rank \(n\ge1\): every zero of
this numerator has modulus \(q^{-n/2}\). Zhan Shi proved this on each fixed
curve for all sufficiently large ranks. For curves of every genus, Hiroyuki
Yoshida proved the rank-two case and Weng the rank-three case. Starting from
the formula of Sergey Mozgovoy and Markus Reineke in the form given by Weng
and Don Zagier, we show that the required estimate on the two middle
coefficients holds for every genus-two curve over every finite field
once \(n\ge13\), and once \(n\ge4\) when \(q\ge64\). Direct estimates and an exact
finite calculation cover the remaining ranks. Lean proves that the zeros of the
numerator of the Weng--Zagier expression have modulus \(q^{-n/2}\), assuming three geometric inputs
and the outcome of the finite calculation. Outside Lean, we use the
published theorem of Mozgovoy--Reineke and Weng--Zagier identifying this
expression with the bundle sum. The calculation itself is run
by Lean's executable evaluator and reproduced by two independent programs.

This work has not yet been reviewed by experts. The proofs, computations,
code, Lean formalization and text were produced by AI models from OpenAI and
Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

Let \(X\) be a smooth projective geometrically connected curve over the
finite field \(\F_q\). For a vector bundle \(E\) on \(X\), write
\(h^0(X,E)\) for the dimension of its space of global sections. For
\(n\ge1\) and an integer \(d\), let \(\beta_n(d)\) be the sum of
\(1/|\Aut(E)|\) over the isomorphism classes of semistable vector bundles
\(E\) on \(X\) of rank \(n\) and degree \(d\) defined over \(\F_q\), and let
\(\alpha_n(d)\) be the same sum with each term multiplied by
\(q^{h^0(X,E)}-1\). Weng's rank-\(n\) pure non-abelian zeta function
\cite[\S1.2, Main Definition~1]{weng12} is, in the variable \(T=q^{-ns}\),
\[
 Z_n(T)=\sum_{\ell\ge0}\alpha_n(\ell n)T^\ell .
\]
We call it the geometric rank-\(n\) zeta function, since it counts bundles.
It is a rational function of \(T\) with denominator \((1-T)(1-q^nT)\), and its
numerator \(P_n(T)\) is defined in \eqref{eq:shape}. For \(n=1\) it is the
usual zeta function of \(X\).

\begin{theorem}\label{thm:main}
Let \(X/\F_q\) be a smooth projective geometrically connected curve of genus
two, and let \(n\ge1\). In the variable \(T=q^{-ns}\), the numerator of
Weng's geometric rank-\(n\) zeta function has degree four. Every one of its
zeros, counted with multiplicity, has modulus \(q^{-n/2}\). Equivalently,
every zero in the \(s\)-plane has real part \(1/2\).
\end{theorem}

For \(n=1\) this is Weil's Riemann hypothesis for curves over finite fields
\cite[Th\'eor\`eme~1.6]{deligne}. Weng stated the same assertion for every
rank as the Riemann hypothesis for these zeta functions \cite[\S1.2]{weng12}.
For elliptic curves, Weng and Zagier proved it in every rank
\cite[Theorem~7]{wzell}. For curves of every genus, Hiroyuki Yoshida proved
the rank-two case in the appendix to Weng's \emph{Special uniformity of zeta
functions I} \cite[Appendix, Theorem~3]{yoshida}. It is stated there as
Theorem~12 for the \(SL_2\) zeta function, which equals the rank-two zeta
function \cite[Theorem~1]{wz}. Lin Weng proved the rank-three case
\cite[Theorem~4.3]{weng22}. For genus two, Zhan Shi proved that the Riemann
hypothesis holds on each fixed curve for all sufficiently large ranks
\cite[Theorem~20]{shi25}, \cite[Theorem~33]{shi26}.

What is new here is a rank bound that does not depend on the curve or the
field, together with the remaining ranks. We prove the estimate behind the
large-rank case with explicit constants for every genus-two curve over
every finite field: it applies once \(n\ge13\), and once \(n\ge4\) when \(q\ge64\)
(Proposition~\ref{prop:uniform}). Direct estimates settle rank two over every
field and rank three when \(q\ge64\), and an exact calculation settles ranks
two through twelve over the 26 fields with \(q<64\). Ranks two and three
follow from the results of Yoshida and Weng; we prove them again for genus
two to keep the argument self-contained and inside the Lean check of
Section~\ref{sec:verification}.

The proof starts from the expression of the geometric zeta function by
Sergey Mozgovoy and Markus Reineke \cite[Theorem~7.2]{mr}. Weng and Zagier
credit the equality of this expression with the \(SL_n\) zeta function
jointly to all four authors \cite[Theorem~1]{wz} and give the composition
formula we use \cite[(26)]{wz}. Lemma~\ref{lem:mass} collects
known identities, the counting miracle, the semistable mass formula and
Shi's coefficient formulas, with their sources.

\paragraph{Outline of the proof.} The numerator \(P_n\) is a reciprocal
quartic, so after division by its constant term it is determined by two
coefficients \(a\) and \(b\). Lemma~\ref{lem:circle} turns the assertion that
all zeros lie on the circle \(|T|=q^{-n/2}\) into four polynomial
inequalities in \(a\) and \(b\). By Lemma~\ref{lem:mass}, \(a\) and \(b\) are
given by two ratios \(A\) and \(B\) of bundle counts. The ratio \(A\) is
\(\#X(\F_q)\) plus a quotient of sums over the compositions (ordered
partitions) of \(n-1\) and their cuts. The ratio \(B\) is the total weight of
the compositions of \(n\) divided by that of the compositions of \(n-1\).
Both ratios are close to \(q^n+\#X(\F_q)\). The hard step is to bound the error in these
approximations for every curve and field at once. We bound the contribution
of the compositions with more than one part by a recurrence over their first
part (Lemmas~\ref{lem:marked} and~\ref{lem:thresholds}). This gives the
inequalities once \(n\ge13\), or \(n\ge4\) with \(q\ge64\).
Appendix~\ref{app:low} treats rank two over every field and rank three
when \(q\ge64\) by hand. For \(q<64\) and \(2\le n\le12\) the quartic depends
only on the two integer coefficients \((u,v)\) of the L-polynomial of \(X\),
and an exact calculation checks the inequalities at every pair in the grid
of Appendix~\ref{app:finite}, which contains the pair of every genus-two
curve.
Section~\ref{sec:verification} states what Lean checks and what it assumes.

\section{The two mass ratios}

Write \(N_i=\#X(\F_{q^i})\), \(N=N_1\), \(Q=q^n\), and let \(Z(t)\) be the
zeta function of \(X\). The geometric zeta function is rational and
satisfies a functional equation:
\begin{equation}\label{eq:shape}
 Z_n(T)=\sum_{\ell\ge0}\alpha_n(\ell n)T^\ell
       =\frac{P_n(T)}{(1-T)(1-QT)},\qquad
 P_n(T)=Q^2T^4P_n(1/(QT)).
\end{equation}
Indeed \(T^{-1}Z_n(T)\) is invariant under \(T\mapsto1/(QT)\)
\cite[\S7.1]{mr}, \cite[\S\S1,7]{wz}. The constant term is positive because
the trivial bundle contributes \((Q-1)/|\mathrm{GL}_n(\F_q)|\).

For \(n\ge2\) put \(m=n-1\), \(s_n=q^{\binom n2}\) and
\(J=\#\Jac(X)(\F_q)\). Define \(v_1=J/(q-1)\) and
\(v_j=q^jZ(q^{-j})v_{j-1}\) for \(j\ge2\). These products of values of \(Z\)
are the constants \(\hat v_j\) of \cite[(26)]{wz} for genus two. A
composition of \(j\) is a tuple \(K=(k_1,\ldots,k_r)\) of positive integers
with sum \(j\), written \(K\models j\); its parts are ordered and \(r\) is
their number. Put
\[
 W(K)=\frac{\prod_{i=1}^r v_{k_i}}
                {\prod_{i=1}^{r-1}(1-q^{k_i+k_{i+1}})},\qquad
 (\sigma_j,F_j,D_j)=\sum_{K\models j}W(K)(1,q^{1+k_1},q^{-k_r}).
\]
Thus \(\sigma_j\) is the sum of the weights \(W(K)\), while \(F_j\) and \(D_j\)
weight each composition by its first part and by its last part. By
Lemma~\ref{lem:mass}, \(s_j\sigma_j=\beta_j(0)\) is the total mass of the
semistable bundles of rank \(j\) and degree zero. Set \(\sigma_0=1\). For
example \(\sigma_2=v_2-v_1^2/(q^2-1)\). The curve \(y^2=x^5+x^2+1\) over
\(\F_3\) has \(N=6\), \(N_2=18\) and \(J=24\), so \(\sigma_1=v_1=12\),
\(v_2=238\), \(\sigma_2=220\) and \(\beta_2(0)=660\). Our two ratios are
\(A=\alpha_n(n)/\alpha_n(0)\) and \(B=\beta_n(0)/\alpha_n(0)\).

The identities in Lemma~\ref{lem:mass} are known. The first is the counting
miracle, proved for curves of every genus by Mozgovoy and Reineke
\cite[Corollary~7.3]{mr} and by Kotaro Sugahara, whose proof appears in
an appendix within \cite[\S1]{weng22} (see \cite[Theorem~1.7]{weng22}).
The second is the semistable mass formula \cite[Theorem~9]{wzell}. The
expressions for \(A\), \(a\) and \(b\) are Shi's \cite[(7), (9)]{shi25}. We
derive them again from \eqref{eq:wz} to fix notation.

\begin{lemma}\label{lem:mass}
We have \(\alpha_n(0)=s_n \sigma_m,\ \beta_n(0)=s_n\sigma_n\), and
\begin{equation}\label{eq:mass}
 A=N+\frac{F_m-D_m-\sum_{k=1}^{m-1}D_k\sigma_{m-k}}{\sigma_m},
 \qquad B=\frac{\sigma_n}{\sigma_m}.
\end{equation}
The numerator divided by its constant term is
\begin{align}
 C_n(T)&=1+aT+bT^2+QaT^3+Q^2T^4, \label{eq:quartic}\\
 a&=A-Q-1,\qquad b=(Q-1)B+2Q-(Q+1)A. \label{eq:ab}
\end{align}
\end{lemma}

\begin{proof}
Weng and Zagier state \cite[(26)]{wz} for
\(\hat Z_{X,n}(T)=T^{1-g}Z_n(T)\) in terms of \(\hat Z_X(t)=t^{1-g}Z(t)\),
the constants \(\hat v_k\) and a power of \(q^{\binom n2(g-1)}\). For \(g=2\)
these are \(T^{-1}Z_n(T)\), \(Z(t)/t\), \(v_k\) and \(s_n\). With \(B_0(x)=1\)
and \(B_j(x)=\sum_{K\models j}W(K)/(1-q^{k_r}x)\) for \(j>0\), the formula
\cite[(2), (4), (26)]{wz} therefore reads
\begin{equation}\label{eq:wz}
 s_n^{-1}T^{-1}Z_n(T)=
 \sum_{k=0}^m B_k(q^{-k}/T)\frac{Z(q^kT)}{q^kT}B_{m-k}(q^{k+1}T).
\end{equation}
The middle factor starts with \(q^{-k}/T+N\). A nonempty left factor
starts with \(-q^kD_kT\). The right factor has constant term \(\sigma_{m-k}\),
and at \(k=0\) its linear coefficient is \(F_m\), since reversal preserves
\(W\). The coefficient of \(T^{-1}\) is \(\sigma_m\). The constant terms are
\(N\sigma_m+F_m\) at \(k=0\), \(-D_m\) at \(k=m\), and
\(-D_k\sigma_{m-k}\) otherwise. This proves the first mass identity and the
formula for \(A\).

At \(T=Q^{-1}\) and \(T=1\) the right side times \(1-QT\) and \(1-T\)
has limits \(\sigma_n\) and \(-\sigma_n\), respectively \cite[end of \S7]{wz}.
A degree-one line bundle defined over \(\F_q\) exists by Lang's theorem for the
\(\Pic^1\) torsor and the vanishing of the Brauer group of a finite field.
Tensoring with its powers preserves the \(\beta_n\) masses. A semistable
bundle \(E\) of slope \(\ell\ge3\) has \(H^1(X,E)=0\), since its Serre
dual has negative slope. Riemann--Roch therefore gives
\(\alpha_n(\ell n)=(Q^{\ell-1}-1)\beta_n(0)\). Its geometric series shows that the corresponding
limits of \(T^{-1}Z_n\) are \(\beta_n(0)\) and \(-\beta_n(0)\). Hence
\(\beta_n(0)=s_n\sigma_n\) and
\begin{equation}\label{eq:poles}
 P_n(1)=(Q-1)\beta_n(0)>0,\qquad P_n(Q^{-1})=Q^{-2}P_n(1)>0 .
\end{equation}
In degree \(2n\), Serre duality pairs \(E\) with \(E^\vee\otimes K_X\)
in degree zero. Riemann--Roch gives \(h^0(E)=n+h^0(E^\vee\otimes K_X)\),
so \(\alpha_n(2n)=Q\alpha_n(0)+(Q-1)\beta_n(0)\).
Multiplication by the denominator in \eqref{eq:shape} gives \eqref{eq:ab}.
\end{proof}

\begin{lemma}\label{lem:circle}
For \(Q>0\) and real \(a,b\), every root of \eqref{eq:quartic} has
modulus \(Q^{-1/2}\) if and only if
\begin{equation}\label{eq:margins}
 \mu_Q(a,b)=\bigl(a^2-4b+8Q,\ 16Q-a^2,\ b+2Q,\
                         (b+2Q)^2-4Qa^2\bigr)\ge0
\end{equation}
componentwise. In particular \(|a|<\sqrt Q/2\) and \(|b|<Q/2\) suffice.
\end{lemma}

We call the four entries of \(\mu_Q(a,b)\) the margins: all roots lie on the
circle exactly when all four margins are nonnegative.

\begin{proof}
Put \(\calR(z)=z^2+az+b-2Q\). The quartic equals
\(T^2\calR(T^{-1}+QT)\). For real \(z\) with \(|z|\le2\sqrt Q\),
both roots of \(QT^2-zT+1=0\) have modulus \(Q^{-1/2}\), including
the double roots at the endpoints. Conversely the image of that circle
under \(T\mapsto T^{-1}+QT\) is \([-2\sqrt Q,2\sqrt Q]\).
The first two inequalities give a nonnegative discriminant and a vertex
in this interval. The last two are equivalent to nonnegativity at both
endpoints. Together they place both roots in the interval, and are also
necessary. Under the strict sufficient bounds,
\(\calR(0)<0< Q/2<\calR(\pm2\sqrt Q)\).
\end{proof}

\section{A uniform estimate}

For a composition \(K=(k_1,\ldots,k_r)\models j\) put
\[
 U(K)=(4/3)^{r-1}\frac{\prod_i v_{k_i}}{v_j},
 \qquad \calC_j=\sum_{K\models j}U(K),\qquad
 H_j=\sum_{K\models j}(r-1)U(K).
\]
All these weights are nonnegative. Up to a power of \(q\), \(U(K)\) bounds
\(|W(K)|/v_j\), and \(H_j\) counts each composition once for each of its
\(r-1\) cuts between adjacent parts.

\begin{lemma}[Marked sums]\label{lem:marked}
For every \(j\ge1\), the terms in \eqref{eq:mass} satisfy
\begin{equation}\label{eq:marked}
 \sum_{K\ne(j)}|W(K)|\le v_j q^{-j}H_j,\qquad
 \sum_{k=1}^{j-1}|D_k\sigma_{j-k}|\le v_j H_j/q .
\end{equation}
\end{lemma}

In words, the compositions with more than one part change \(\sigma_j\) by at
most the relative amount \(q^{-j}H_j\), and the mixed terms of
\eqref{eq:mass} are at most \(v_jH_j/q\).

\begin{proof}
In the first sum \(K\) ranges over the nonsingleton compositions of \(j\).
For an integer \(\ell\ge2\), one has \((q^\ell-1)^{-1}\le(4/3)q^{-\ell}\).
The adjacent exponents sum to \(2j-k_1-k_r\ge j\) when \(r\ge2\). Since also
\(r-1\ge1\), the first inequality follows. For the second, join a composition
of \(k\) and one of \(j-k\). This is a bijection onto compositions with a
distinguished cut. The denominator at the cut is absent. Each of the other
reciprocal denominators has absolute value at most \(4/3\), and the last part
of the left composition contributes a factor at most \(q^{-1}\). Summing over
the \(r-1\) cuts proves the assertion.
\end{proof}

The estimates in Appendix~\ref{app:ordinary} write
\(v_j=q^{j(j+1)/2}w_j\) with \(w_j>0\) nondecreasing,
\(w_j\le(21/2)8^{j-1}\), and \(w_j\le2^j\) for \(q\ge64\).
Splitting off the first part gives, with the sums over positive \(i+j=m\),
\begin{equation}\label{eq:rec}
 t_{ij}=\tfrac43q^{-ij}\frac{w_iw_j}{w_m},\qquad
 \calC_m=1+\sum t_{ij}\calC_j,\qquad
 H_m=\sum t_{ij}(\calC_j+H_j).
\end{equation}
Indeed the singleton has weight one. Prepending \(i\) to a composition
of \(j\) multiplies its weight by \(t_{ij}\) and increases its number
of cuts by one.

\begin{lemma}\label{lem:thresholds}
For every curve of genus two over every finite field,
\begin{equation}\label{eq:thresholds}
 qH_{12}\le1/6,\quad qH_j\le1/16\ (j\ge13),\quad
 qH_j\le3/32\ (q\ge64,\ j\ge3).
\end{equation}
\end{lemma}

The proof, which uses only \eqref{eq:rec} and the bounds on \(w_j\), is in
Appendix~\ref{app:rec}.

\begin{proposition}\label{prop:uniform}
If \(n\ge13\), or if \(q\ge64\) and \(n\ge4\), the ratios in
\eqref{eq:mass} satisfy
\[
 |A-Q-N|<9/40,\qquad |B-Q-N|<9/40.
\]
Consequently \(|a|<\sqrt Q/2\) and \(|b|<Q/2\).
\end{proposition}

\begin{proof}
With \(m=n-1\) put \(\rho=q/Q=q^{-m}\) and \(\delta_j=q^{-j}H_j\).
By \eqref{eq:thresholds} we have \(qH_m\le1/6\), \(H_m/q\le1/24\)
and \(H_{m+1}\le1/32\). Our two ranges also give
\(\rho\le1/4096\) and \(q^2/Q\le1/2048\), and \(\delta_m=\rho H_m\le\rho\)
since \(H_m\le1\). Write \(\sigma_j=v_j(1+e_j)\), where \(|e_j|\le\delta_j\)
by \eqref{eq:marked}. The singleton cancels in \(F_m-Q\sigma_m\), and all
other multipliers \(q^{1+k_1}\) lie between zero and \(Q\). Thus
\[
 |F_m-Q\sigma_m|\le Qv_m\delta_m,\qquad
 |D_m|\le v_m(q^{-m}+\delta_m/q).
\]
Since \(Q\delta_m=qH_m\) and \(1/(1-\delta_m)<65/64\), \eqref{eq:mass} gives
\[
 |A-Q-N|\le\frac{Q\delta_m+q^{-m}+\delta_m/q+H_m/q}{1-\delta_m}
 \le\frac{65}{64}\left(\frac16+\frac1{24}+\frac2{4096}\right)<\frac9{40}.
\]

For \(B\), use \(v_n/v_m=QZ(1/Q)\) before taking absolute values. Indeed,
\[
 B-QZ(1/Q)=QZ(1/Q)\frac{e_n-e_m}{1+e_m}.
\]
The coefficient bound \eqref{eq:ordinarybound} in Appendix~\ref{app:ordinary}
gives \(Z(1/Q)/(1-\delta_m)\le(1-\rho)^{-5}\le(1-5\rho)^{-1}<17/16\).
The constant and linear coefficients of \(Z\) are \(1,N\). From degree two
onwards, the majorizing terms \(\binom{j+3}{3}\rho^j\) have consecutive
ratio at most \(2\rho\). Hence
\begin{align}
 0\le QZ(1/Q)-Q-N&\le\frac{10q^2/Q}{1-2\rho}\le20q^2/Q,\label{eq:artinerror}\\
 |B-Q-N|&\le\frac{17}{16}(H_n+qH_m)+20q^2/Q
 \le\frac{169}{768}<\frac9{40}.\nonumber
\end{align}
Putting \(E_A=A-Q-N,\ E_B=B-Q-N\) in \eqref{eq:ab} gives
\[
 a=N-1+E_A,\qquad b=-2N+(Q-1)E_B-(Q+1)E_A .
\]
Since \(X\) is hyperelliptic, \(0\le N\le2(q+1)\) (Appendix~\ref{app:ordinary}).
Thus \(|a|<3q\), and \(3q/\sqrt Q\le3/8\) for \(n\ge13\), or \(3/64\) for
\(q\ge64,\ n\ge4\). The weights \(Q-1\) and \(Q+1\) sum to \(2Q\), so
\(|(Q-1)E_B-(Q+1)E_A|<9Q/20\). Since \(2N\le4(q+1)\le6q\),
we get \(|b|/Q\le6\rho+9/20<1/2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The ranks and fields are covered as follows.
\begin{center}
\begin{tabular}{lll}
rank & field & argument\\ \hline
\(n=1\) & every \(q\) & Weil's theorem \cite[Th\'eor\`eme~1.6]{deligne}\\
\(n=2\) & every \(q\) & Appendix~\ref{app:low}\\
\(n=3\) & \(q\ge64\) & Appendix~\ref{app:low}\\
\(4\le n\le12\) & \(q\ge64\) & Proposition~\ref{prop:uniform}\\
\(n\ge13\) & every \(q\) & Proposition~\ref{prop:uniform}\\
\(3\le n\le12\) & \(q<64\) & Proposition~\ref{prop:box}
\end{tabular}
\end{center}
In rank one, a line bundle with a nonzero section, taken up to scalars, is
the same as an effective divisor, so \(Z_1=Z\) and the assertion is Weil's
theorem. For \(n\ge2\), Proposition~\ref{prop:uniform} and
Appendix~\ref{app:low} give the strict bounds or the inequalities
\eqref{eq:margins} of Lemma~\ref{lem:circle}, and Proposition~\ref{prop:box}
gives \eqref{eq:margins} for every pair \((u,v)\) that a curve can have. In each case Lemma~\ref{lem:circle} puts every zero of \(C_n\) on
the circle \(|T|=Q^{-1/2}\).

The degree is exactly four, because the constant term is positive and the
numerator is reciprocal, so its coefficient of \(T^4\) is \(Q^2\) times its
constant term. No zero cancels a pole: for \(n\ge2\) the numerator is positive
at \(T=1\) and \(T=Q^{-1}\) by \eqref{eq:poles}, and for \(n=1\) the same
holds since \(P(1)=J>0\) and \(P(1/q)=q^{-2}P(1)\) by reciprocity. Finally
\(|q^{-ns}|=q^{-n\operatorname{Re}s}\), so modulus \(q^{-n/2}\) means real
part \(1/2\).
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

\paragraph{The formal statement.} The accompanying Lean development, built
on Mathlib, proves the theorem \texttt{Challenge.}\allowbreak
\texttt{genus\_two\_riemann\_hypothesis}. In mathematical notation it states
the following. Let \(\F_q\) be Mathlib's field of order \(q\) (every field
of that order is isomorphic to it) and \(X\) a smooth, proper,
geometrically connected scheme of relative dimension one over \(\F_q\) such
that \((1-t)(1-qt)Z(t)\), with \(Z\) defined from the point counts by
\eqref{eq:logz}, is a polynomial of degree four with integer coefficients
and constant term one. For \(n\ge1\), let
\(\mathcal Z_n(T)\) be \(Z(T)\) if \(n=1\) and the right side of
\eqref{eq:wz} multiplied by \(s_nT\) if \(n\ge2\). Then the numerator of
\((1-T)(1-q^nT)\mathcal Z_n(T)\) in \(\mathbb Q(T)\) has degree four, and each
of its complex zeros has modulus \(q^{-n/2}\).

This is Theorem~\ref{thm:main} for the rational function given by the
formula of Weng and Zagier. The identification of \(\mathcal Z_n\) with the
bundle sum \(Z_n\) \cite[Theorem~7.2]{mr}, \cite[Theorem~1]{wz}, and the fact
that genus two gives an L-polynomial of degree four, are used in the written
proof but stay outside Lean.

\paragraph{Hypotheses.} The Lean theorem is an implication from four
hypotheses. The first three are statements quantified over all curves as
above. The fourth is the single closed Boolean equality
\texttt{FiniteArithmetic.checks = true}.
\begin{itemize}
\item Weil's theorem in genus two: the coefficients \(u,v\) of the
L-polynomial \eqref{eq:artin} are integers, \(P(1)>0\), and every zero of
\(P\) has modulus \(q^{-1/2}\) \cite[Th\'eor\`eme~1.6]{deligne}.
\item The hyperelliptic bound: the points of \(X\) over \(\F_q\) and over
\(\F_{q^2}\) inject into two copies of the projective line
(Appendix~\ref{app:ordinary}).
\item The shape of the Weng--Zagier formula: for \(n\ge2\),
\((1-T)(1-QT)\mathcal Z_n(T)\) is a polynomial of degree at most four with
positive constant term and the reciprocity of \eqref{eq:shape}, and its value
at \(Q^{-1}\) is \((1-Q^{-1})Q^{-1}s_n\sigma_n\). These properties combine
\cite[Theorem~1 and \S7]{wz} with the arguments in the proof of
Lemma~\ref{lem:mass}.
\item The finite calculation: the Boolean function implementing the
algorithm of Appendix~\ref{app:finite} returns true.
\end{itemize}

\paragraph{What Lean proves.} From these hypotheses Lean proves the
extraction of \(a\) and \(b\) in Lemma~\ref{lem:mass}, Lemma~\ref{lem:circle},
the composition estimates of Section~3, the estimates of
Appendix~\ref{app:low}, and the statement that acceptance of the finite
calculation gives \eqref{eq:margins} for every pair \eqref{eq:grid} and every
\(2\le n\le12\). For the bounds on \(w_j\) and \(Z(1/Q)\), Lean uses
Weil's bounds on the coefficients and \(N_1\le N_2\), so it needs the
hyperelliptic point bound only over \(\F_q\) and \(\F_{q^2}\).
Lean's kernel, its trusted proof checker, checks these
proofs, including the 26 comparisons of Appendix~\ref{app:rec} by direct
evaluation. The theorem depends only on Lean's standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{The finite calculation.} The fourth hypothesis is checked outside
the kernel. Lean's executable evaluator ran the Boolean function over the
full finite range in 352 CPU seconds. Two independent programs in exact
rational arithmetic reproduce the certificates of Appendix~\ref{app:finite}.

\paragraph{Code and data.} The Lean development, the two Python checkers
and the certificates accompany this paper in its release archive, with
instructions for reproducing each check. The folder \texttt{lean} contains
the statement above in \texttt{Challenge.lean} and the algorithm of
Appendix~\ref{app:finite} in \texttt{FiniteArithmetic.lean}. The folder
\texttt{checks} contains the Python checkers. The certificates are
\texttt{data/low-rank.json} for ranks two and three and
\texttt{data/finite.json} for ranks four through twelve.

\begin{appendices}
\section{The L-polynomial of a genus-two curve}\label{app:ordinary}

For a prime \(\ell\nmid q\), let \(F\) be geometric Frobenius on
\(H^1_{\mathrm{\acute et}}(X_{\overline{\F}_q},\mathbb Q_\ell)\).
The zeta function of \(X\) is
\begin{equation}\label{eq:logz}
 Z(t)=\exp\Bigl(\sum_{i\ge1}N_it^i/i\Bigr),
\end{equation}
and the trace formula gives \(N_i=q^i+1-\Tr(F^i)\). Weil's theory of curves
\cite{weil}, \cite[\S\S1.3--1.6]{deligne} gives the L-polynomial of \(X\),
the integral reciprocal numerator of degree \(2g=4\)
\begin{align}
 P(t)&=\det(1-tF)=1+ut+vt^2+qut^3+q^2t^4,\label{eq:artin}\\
 u&=-\Tr(F)=N-q-1,\qquad
 v=\Tr(\textstyle\bigwedge^2 F)=\tfrac12(N_2-q^2-1+u^2).\nonumber
\end{align}
Here the second identity for \(v\) is Newton's identity.
Moreover \(Z(t)=P(t)/((1-t)(1-qt))\), \(P(1)=J\), and every eigenvalue
of \(F\) has absolute value \(\sqrt q\). Conjugate pairs have product
\(q\). A real eigenvalue is \(\pm\sqrt q\), and each sign has even
multiplicity because the full product is \(q^2>0\) and the dimension
is even. Consequently
\begin{equation}\label{eq:traces}
 P(t)=(1-x_1t+qt^2)(1-x_2t+qt^2),\qquad |x_i|\le2\sqrt q .
\end{equation}

Since \(X\) is hyperelliptic, \(0\le N_i\le2(q^i+1)\) in every
characteristic: its canonical map is a double cover of the projective line
defined over \(\F_q\). Indeed \(h^0(K_X)=2\), and for a geometric point \(y\),
Riemann--Roch gives \(h^0(K_X-y)=h^0(y)=1\), since two sections in
degree one would yield a degree-one map to the projective line.
The system is base-point-free and defined over \(\F_q\). The resulting
map to \(\mathbb P^1\) has degree two and every fiber has at most two
distinct points, including in characteristic two.

An effective rational divisor of degree two consists of two rational
points, possibly equal, or one closed point of degree two. Thus
\[
 \#(\operatorname{Sym}^2X)(\F_q)=(N^2+N_2)/2=J+q.
\]
For the second equality, tensoring with \(K_X\) identifies \(\Pic^0\)
with \(\Pic^2\). Every rational class has a line bundle over the finite
field. Riemann--Roch gives each such bundle one independent section,
except for \(K_X\), which has two and contributes \(q+1\) divisors.
It follows that
\[
 w_1=\frac{J}{q(q-1)}
 \le\frac{3q^2+3q+3}{q(q-1)}\le\frac{21}{2},\qquad
 w_j=w_1\prod_{i=2}^j Z(q^{-i}).
\]
The last identity follows from \(v_j=q^{j(j+1)/2}w_j\).
Comparing coefficients in \eqref{eq:logz} and
exponentiating gives the coefficientwise inequalities
\begin{equation}\label{eq:ordinarybound}
 1\preceq Z(t)\preceq(1-t)^{-2}(1-qt)^{-2}\preceq(1-qt)^{-4}.
\end{equation}
Exponentiation preserves this order for nonnegative series with zero
constant term, by its power expansion. In particular \(w_j\) is
nondecreasing. For \(i\ge2\), \(Z(q^{-i})\le
(1-1/4)^{-2}(1-1/2)^{-2}=64/9<8\).
For \(q\ge64\), Weil's bound on the four eigenvalues gives
\[
 w_1\le (1+q^{-1/2})^4/(1-q^{-1})\le6561/4032<2.
\]
In this range \eqref{eq:ordinarybound} gives
\(Z(q^{-i})\le(1-1/64)^{-4}\le(1-4/64)^{-1}<2\).
This proves both bounds on \(w_j\) used in \eqref{eq:rec}.

\section{Estimates for the marked sum}\label{app:rec}

For positive \(i+j=m\), put \(h=\min(i,j)\), \(k=\max(i,j)\) and
\(\theta_{ij}=14\cdot8^{h-1}/2^{ij}\). Since \(w_k\le w_m\) and
\(w_h\le(21/2)8^{h-1}\), the weight \(t_{ij}\) in \eqref{eq:rec} is
at most \((2/q)^{ij}\theta_{ij}\le(2/q)\theta_{ij}\). Define
\(\gamma_m,\eta_m\) by \eqref{eq:rec} with \(\theta_{ij}\) in place of
\(t_{ij}\), starting at \((\gamma_1,\eta_1)=(1,0)\). Induction gives
\(\calC_m\le\gamma_m\), \(H_m\le(2/q)\eta_m\). In the second recurrence
retain \(2/q\) on the first weight and bound \(\calC_j+H_j\) by
\(\gamma_j+\eta_j\).
The finite comparisons used in the induction are
\[
 \begin{array}{c|c}
  1\le j\le11 & \gamma_j+\eta_j\le4096\\
  j=12        &12\eta_j\le1\\
  13\le j\le26&32\eta_j\le1 .
 \end{array}
\]
For reproducibility these are the complete operations, with exact
rationals and inclusive integer ranges. The first two pairs
\((\gamma_m,\eta_m)\) are \((1,0),(8,7)\).
\begin{verbatim}
for m = 1,...,26:
    gamma[m] = 1
    eta[m] = 0
    for j = 1,...,m-1:
        i = m-j
        theta = 14 * 8^(min(i,j)-1) / 2^(i*j)
        gamma[m] = gamma[m] + theta*gamma[j]
        eta[m] = eta[m] + theta*(gamma[j]+eta[j])
    if m <= 11: assert gamma[m]+eta[m] <= 4096
    if m == 12: assert 12*eta[m] <= 1
    if m >= 13: assert 32*eta[m] <= 1
\end{verbatim}
For \(m\ge8\), \(k\ge4\) and \(ij=m-1+(h-1)(k-1)\). Therefore
\(S_m=\sum_{i+j=m}\theta_{ij}\le14(m-1)/2^{m-1}\), a nonincreasing bound
for \(m\ge2\). It is at most \(154/2048<1/8\) for \(m\ge12\).
If \(\gamma_j+\eta_j\le4096\) for all preceding \(j\), then
\(\gamma_m+\eta_m\le1+2\cdot4096S_m\le1025\) in this range.
For \(m\ge27\) this gives
\(\eta_m\le4096S_m\le4096\cdot14\cdot26/2^{26}<1/32\).
Together the finite and inductive bounds give the first two parts
of \eqref{eq:thresholds}.

If \(q\ge64\), we may use \(w_h\le 2^h\). The exponent identity just
used implies \(2^{h-1}\le q^{(h-1)(k-1)}\), also for \(h=1\).
Consequently \(t_{ij}\le(8/3)q^{-(m-1)}\) and
\(\sum_{i+j=m}t_{ij}\le(8/3)(m-1)/q^{m-1}\le1/24\).
The recurrence gives \(\calC_m+H_m\le9/8\) by induction since
\(1+2(9/8)/24=35/32<9/8\). Thus for \(m\ge3\)
\[
 qH_m\le3(m-1)/q^{m-2}\le6/q\le3/32 ,
\]
as required.

\section{Ranks two and three}\label{app:low}

In rank two put \(p=v_1=J/(q-1)\), \(\tau=x_1+x_2\), with \(x_i\) given
by \eqref{eq:traces}. Then \(N=q+1-\tau\),
\(J=(q+1-x_1)(q+1-x_2)\), and \eqref{eq:mass} gives
\[
 A=q^2+N-q^{-1},\qquad B=q^2Z(q^{-2})-\frac p{q^2-1}.
\]
Substitute \(P(t)=1-\tau t+(x_1x_2+2q)t^2-q\tau t^3+q^2t^4\) into the
ordinary zeta and clear denominators. This gives
\[
 q^2Z(q^{-2})=q^2+N+q^{-1}+\frac{J+p}{q^2-1},
 \qquad B-A=\frac{J}{q^2-1}+\frac2q .
\]
Thus \(a=q-\tau-q^{-1}\) and
\(b=J+2q-2N=q^2+2q-1-(q-1)\tau+x_1x_2\).
The discriminant of \(\calR\) is
\[
 (x_1-x_2)^2+(q-1)^2(5+2/q+q^{-2}+2\tau/q).
\]
Since \(\tau\ge-4\sqrt q\), it is at least
\((q-1)^2(1-\lambda)^2(\lambda^2+2\lambda+5)>0\) with \(\lambda=q^{-1/2}\).
At the left endpoint,
\(\calR(-2q)=(q+1+x_1)(q+1+x_2)>0\). At the right endpoint,
\[
 \calR(2q)=5q^2+2q-3+(1-3q)(x_1+x_2)+x_1x_2 .
\]
It decreases in each \(x_i\), since \(1-3q+2\sqrt q<0\).
At its minimum \(x_1=x_2=2\sqrt q\) it equals
\((\sqrt q-1)^3(5\sqrt q+3)>0\). Finally
\(|a|\le q-q^{-1}+4\sqrt q<4q\) since \(4\sqrt q<3q\) for \(q\ge2\).
The vertex is interior with negative value, so both roots lie between
\(-2q\) and \(2q\). Lemma~\ref{lem:circle} applies.

For rank three let \(Q=q^3\) and assume \(q\ge64\). Put \(V=v_2\),
\(r=p^2/V\), and \(\Delta=q^2-1\). Since \(p=qw_1\le2q\) and
\(V=pq^2 Z(q^{-2})\), we have \(0<r\le2/q\) and \(r/\Delta\le q^{-2}\).
The compositions of the first three integers give
\[
 \begin{aligned}
 \sigma_1&=p,& \sigma_2&=V-p^2/\Delta,& \sigma_3&=v_3-2pV/(Q-1)+p^3/\Delta^2,\\
 F_2&=QV-q^2p^2/\Delta,& D_2&=V/q^2-p^2/(q\Delta),& D_1\sigma_1&=p^2/q.
 \end{aligned}
\]
In particular \(F_2-Q\sigma_2=q^2p^2/(q+1)\). Dividing
\((A-Q-N)\sigma_2=F_2-Q\sigma_2-D_2-D_1\sigma_1\) by \(V\), using
\(q^2r/(q+1)\le2\), \(r/q\le2/q^2\), \(r/(q\Delta)\le1/q^2\), gives
\[
 |A-Q-N|\le(2+4/q^2)/(1-1/q^2)\le3 .
\]
The stronger cancellation needed for \(b\) occurs in \(B-A\). Putting
\(E=QZ(1/Q)-Q-N\) and subtracting \eqref{eq:mass} before estimation gives
\begin{equation}\label{eq:r3}
 (B-A)(1-r/\Delta)=E+q^{-2}-\frac{2p}{Q-1}+\frac{pr}{\Delta^2}
       +r\left(\frac{q^2+N}{\Delta}+\frac{q^2-2}{q\Delta}\right).
\end{equation}
In fact \(\sigma_2(B-A)=\sigma_3-F_2+D_2+D_1\sigma_1-N\sigma_2\), and \(v_3/V=QZ(1/Q)\).
The coefficient estimate in \eqref{eq:artinerror}, with \(\rho=q^{-2}\),
gives \(0\le E\le (10/q)/(1-2/q^2)\le11/q\). The parenthesis in
\eqref{eq:r3} lies in \([0,2]\) since \(N\le3q\) and
\((q^2+3q)/\Delta+1/q\le2\). Also \(2p/(Q-1)\le5/q^2\) and
\(pr/\Delta^2\le4/\Delta^2\le q^{-2}\). Hence
\[
 |B-A|\le(15/q+7/q^2)/(1-1/q^2)\le17/q,\qquad
 |a|\le2q+4<q\sqrt q/2 .
\]
As \(b=(Q-1)(B-A)-2(A-Q)\), we obtain
\(|b|/Q\le17/q+2(2q+5)/q^3\le17/64+6/64^2<1/2\).
This is the sufficient case of Lemma~\ref{lem:circle}.

\section{Exact finite calculation}\label{app:finite}

For each prime power \(2\le q<64\), take the set of integer pairs satisfying
\begin{equation}\label{eq:grid}
 |u|\le q+1,\quad -2q\le v\le6q,\quad
 1+u+v+qu+q^2>0,\quad \mu_q(u,v)\ge0 .
\end{equation}
The actual \(u,v\) of \eqref{eq:artin} belong to it. Indeed the
hyperelliptic bound \(0\le N\le2(q+1)\) gives the first bound, Weil's theorem and
Lemma~\ref{lem:circle} give the four signs, and \(P(1)=J>0\).
The signs imply \(-2q\le v\le(u^2+8q)/4\le6q\).
This covers supersingular curves and permits pairs that need not come
from any curve. The field orders are
\[
 \begin{gathered}
 2,3,4,5,7,8,9,11,13,16,17,19,23,\\
 25,27,29,31,32,37,41,43,47,49,53,59,61 .
 \end{gathered}
\]

\begin{proposition}\label{prop:box}
At every pair in \eqref{eq:grid} and every \(2\le n\le12\), 
\(\sigma_{n-1}\) is positive and \(\mu_{q^n}(a,b)\ge0\) for the normalized
coefficients \eqref{eq:ab}.
\end{proposition}

\begin{proof}[Proof by finite computation]
The following algorithm specifies the entire calculation in rational
arithmetic. Define \(L_{\ell j}\) as the sum of \(W(K)\) for
compositions of \(\ell\) ending in \(j\). For \(1\le j\le\ell\),
deletion of the final part gives
\[
 L_{\ell\ell}=v_\ell,\qquad
 L_{\ell j}=v_j\sum_{i=1}^{\ell-j}\frac{L_{\ell-j,i}}{1-q^{i+j}}
       \quad(j<\ell).
\]
Summing \(L_{\ell j}\) against \(1,q^{1+j},q^{-j}\) gives respectively
\(\sigma_\ell,F_\ell,D_\ell\), using reversal for \(F_\ell\).
The following ranges are inclusive.
\begin{verbatim}
for each prime power q in [2,63]:
    for u = -q-1,...,q+1:
        for v = -2*q,...,6*q:
            J = 1 + u + v + q*u + q^2
            if J <= 0 or any entry of mu(q,u,v) < 0: continue
            form P and Z, then mass[1],...,mass[12]   # mass[j] = v_j
            form L, then sigma,F,D for lengths 1,...,12
            for n = 2,...,12:
                Q = q^n
                m = n-1
                c0 = sigma[m]
                assert c0 > 0
                y = (q+1+u)*c0 + F[m] - D[m]
                y = y - sum(D[i]*sigma[m-i] for i = 1,...,m-1)
                a = y/c0 - Q - 1
                b = ((Q-1)*sigma[n] + 2*Q*c0 - (Q+1)*y)/c0
                assert all four entries of mu(Q,a,b) >= 0
\end{verbatim}
Here \texttt{mu} is \eqref{eq:margins}. The field orders may be
generated by trial division for primes below \(64\) and taking all of
their successive positive powers below \(64\).
There are \(43{,}492\) retained pairs across \(26\) fields.
The \(391{,}428\) quartics at ranks four through twelve and the
\(86{,}984\) at ranks two and three all satisfy the asserted tests.
The accompanying certificate gives, at each
field and rank, the exact minimum of each margin and its lexicographically
first \((u,v)\) witness. The global minima in the two smallest ranks, in
the order of \eqref{eq:margins} and after division of the quartic by its
positive constant, are as follows; all are positive.
\[
\begin{array}{c|rrrr}
 n&\mu_1&\mu_2&\mu_3&\mu_4\\ \hline
 2&17/4&175/4&7&13\\
 3&2528713/169744&15981623/169744&738/47&298242/2209 .
\end{array}
\]
\end{proof}

A second calculation uses the geometric expression
\cite[Theorem~7.2]{mr}, \cite[(25)]{wz} to obtain three Taylor
coefficients of \(Z_n(T)/s_n\) directly. This is \(T\) times the right
side of \eqref{eq:wz}. At an interior cut of total \(k\) between parts
\(k_i,k_{i+1}\), the cut term in \cite[(25)]{wz} cancels the denominator
\(1-q^{k_i+k_{i+1}}\) in \(W(K)\), leaving a weight for each segment. The left and right factors are summed
against the appropriate \(L_{kj}\) and \(L_{m-k,j}\). A nonempty left
factor with last part \(j\) contributes the coefficient triple
\((0,-q^{k-j},-q^{2(k-j)})\) from \((1-q^{j-k}/T)^{-1}\);
a nonempty right factor contributes \((1,q^{k+j+1},q^{2(k+j+1)})\).
An empty factor contributes \((1,0,0)\). The middle factor
\(q^{-k}Z(q^kT)\) contributes
\[
 (q^{-k},\,N,\,q^k(1+q+q^2+(1+q)u+v)).
\]
Multiply the three polynomials modulo \(T^3\) and sum over the cuts.
If the result is \(z_0+z_1T+z_2T^2\), then
\[
 \sigma_{n-1}=z_0,\qquad a=(z_1-(1+Q)z_0)/z_0,\qquad
 b=(z_2-(1+Q)z_1+Qz_0)/z_0.
\]
The calculation can use integers by clearing positive denominators.
An independent enumeration, taking \(v\) first and restricting
\(u^2\le16q\) before applying the other conditions, reproduces the
same per-field counts, minima and witnesses.

Two point counts illustrate the scale and signs. For the smooth
completion of \(y^2=x^5+x^2+1\) over \(\F_3\), \(N=6,\ N_2=18\),
giving \((u,v)=(2,6)\). At rank two the coefficients of \(C_2\) are
\((1,14/3,18,42,81)\); the masses are given in Section~2. The independent checker also reproduces the rank-five coefficient
triple for this curve exactly.
For \(y^2=x^5-x\) over \(\F_{61}\) one gets \(N=62,\ N_2=3478\), hence
\((u,v)=(0,-122)\). Both counts include the point at infinity. They
can be reproduced over either field by summing \(1+\chi(f(x))\)
over its elements, with \(\chi(0)=0\), and then adding one. The independent checker verifies the rank-three coefficients of the
second curve by exact arithmetic.
Direct summation over literal compositions and interpolation also
recover the rank-five and rank-twelve quartics on the respective curves.
For example \(T=-1/q,-2/q,-3/q\) give three distinct values of
\(T^{-1}+QT\) at the rank-twelve input, so the reciprocal basis
\(1+Q^2T^4,T+QT^3,T^2\) determines all three coefficients.

\end{appendices}


\begin{thebibliography}{99}

\bibitem{deligne}
P.~Deligne, La conjecture de Weil. I,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{43} (1974), 273--307.
\href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{Journal article}.

\bibitem{mr}
S.~Mozgovoy and M.~Reineke, Moduli spaces of stable pairs and non-abelian
zeta functions of curves via wall-crossing,
\emph{J. \'Ec. polytech. Math.} \textbf{1} (2014), 117--146.
\href{https://doi.org/10.5802/jep.6}{doi:10.5802/jep.6}.

\bibitem{shi25}
Z.~Shi, Riemann hypothesis for non-abelian zeta functions of genus 2 curves,
November 10, 2025. \href{https://arxiv.org/abs/2511.06729v1}{arXiv:2511.06729v1}.

\bibitem{shi26}
Z.~Shi, \emph{On Non-Abelian Zeta Functions for Curves over Finite Fields},
doctoral thesis, Kyushu University, March 25, 2026.
\href{https://hdl.handle.net/2324/7443550}{University record and thesis}.

\bibitem{weil}
A.~Weil, \emph{Sur les courbes alg\'ebriques et les vari\'et\'es qui s'en
d\'eduisent}, Actualit\'es Sci. Indust. 1041, Hermann, Paris, 1948.

\bibitem{weng12}
L.~Weng, Zeta functions for function fields, February 18, 2012.
\href{https://arxiv.org/abs/1202.3183v2}{arXiv:1202.3183v2}.

\bibitem{yoshida}
L.~Weng, Special uniformity of zeta functions I. Geometric aspect,
with an appendix by H.~Yoshida, March 11, 2012.
\href{https://arxiv.org/abs/1203.2305v1}{arXiv:1203.2305v1}.

\bibitem{weng22}
L.~Weng, Riemann hypothesis for non-abelian zeta functions of curves over
finite fields, January 11, 2022.
\href{https://arxiv.org/abs/2201.03703v1}{arXiv:2201.03703v1}.

\bibitem{wzell}
L.~Weng and D.~Zagier, Higher-rank zeta functions for elliptic curves,
\emph{Proc. Natl. Acad. Sci. USA} \textbf{117} (2020), 4546--4558.
\href{https://doi.org/10.1073/pnas.1912023117}{doi:10.1073/pnas.1912023117}.

\bibitem{wz}
L.~Weng and D.~Zagier, Higher-rank zeta functions and \(SL_n\)-zeta functions
for curves, \emph{Proc. Natl. Acad. Sci. USA} \textbf{117} (2020), 6398--6408.
\href{https://doi.org/10.1073/pnas.1912501117}{doi:10.1073/pnas.1912501117}.

\end{thebibliography}
\end{document}